\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,booktabs,mathtools,microtype}
\usepackage[hypertexnames=false,hidelinks]{hyperref}
\hypersetup{pdftitle={Cusp orders of eta quotients and reflective modular forms},pdfauthor={Junmin Yan}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathbb H}
\newcommand{\GG}{\widetilde\Gamma_0}

\newcommand{\LL}{\mathcal L}
\newcommand{\ee}{\mathrm e}
\newcommand{\ve}{\mathbf e}
\newcommand{\one}{\mathbf 1}
\newcommand{\sm}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newcommand{\eps}{\varepsilon}
\newcommand{\gen}[1]{\langle #1\rangle}

\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\sgn}{sig}

\DeclareMathOperator{\Mp}{Mp}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\supp}{supp}

\begin{document}
\title[Cusp orders and reflective modular forms]{Cusp orders of eta quotients\\ and reflective modular forms}
\author{Junmin Yan}
\address{School of Mathematics and Statistics,\newline
\hspace*{\parindent}Wuhan University, Wuhan 430072, China}
\email{glorysensitives@gmail.com}
\date{}
\begin{abstract}
We study Problems 13.5 and 13.7 in Borcherds' 2000 paper on
reflection groups of Lorentzian lattices.
For a nonconstant holomorphic eta quotient on $\Gamma_0(N)$ we
prove that the largest local cusp order is at least $\sqrt N/24$,
with equality precisely for $\eta(\sqrt N\,\tau)$ at square level.
The normalized maximum has a locally finite set of values.
This gives a finite classification for Problem 13.5 and singles out
the input of Problem 13.7 at the largest possible level $576$.
We classify the cuspidal quotients in this range whose reciprocals
are reflective and determine when their Weil inductions vanish.
For the thirty classical multiplicative eta products, scalar
reflectivity bounds the lattice level by the least common multiple
of the active indices, and the induction
on the resulting lattices is nonzero precisely when the greatest
common divisor of those indices is one. We prove a
polynomiality theorem for the number of genera of bounded level.
For $1/\eta(24\tau)$ we give representatives in every rank and
a cancellation theorem for scaled hyperbolic planes. Among compatible
classes in signature $(n,n+1)$, the proportions with zero induction
and with scalar reflectivity are asymptotic to $59/(29n)$ and
$45/(116n^4)$, respectively.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

In the final section of his 2000 paper \emph{Reflection groups of
Lorentzian lattices}, Borcherds proposed the classification of
holomorphic eta quotients whose cusp orders are at most one
\cite[Problem 13.5]{Bor00}. He also raised the problem of finding
an even lattice for which $1/\eta(24\tau)$ is reflective on
$\Gamma_0(24^2)$ \cite[Problem 13.7]{Bor00}. We show that the
first problem determines the scalar input of the second. The
largest possible ambient level is $24^2$, and the unique
nonconstant quotient at this level is $\eta(24\tau)$.

The transformation law of Dedekind's eta function makes a finite
product of its rescalings particularly easy to study at the cusps.
Newman \cite{New57,New59} gave congruence criteria for modular
functions built from such products. Ligozat's formula \cite{Lig}
expresses their cusp orders in terms of greatest common divisors.
The study of multiplicative coefficients led Dummit, Kisilevsky and
McKay \cite{DKM} to a distinguished list of eta products, and Martin
\cite{Martin} to a classification of multiplicative eta quotients under
a Fricke condition. These questions concern the coefficients of the
expansion at infinity. Here the restriction is on the leading
exponent at \emph{every} cusp.

A direct comparison with He and McKay \cite[Table 1]{HM} will be
useful. Of the thirty classical multiplicative eta products, exactly
twenty-eight have order one everywhere at their respective levels
in this paper. The other two have order $1/2$ at some cusps.
We will treat all thirty in the same lattice problem.

The restriction on orders comes from the theory of reflection
groups. In 1998 Borcherds \cite{Bor98} developed a singular theta
correspondence that relates
negative Fourier terms to singularities on rational quadratic
divisors. In \cite[\S11]{Bor00} he formulated a condition on a scalar
modular form which ensures that the singularities under consideration
lie on root mirrors. A small pole at a cusp can contribute to several
components of the Weil representation. The orders in the discriminant
group of the corresponding components matter. Even when every
component passes this test, summation over cosets can cancel the
entire induced form. The distinction between these two tests is central to Problem 13.7.

\subsection{The maximum cusp order}
Put $\eta_d(\tau)=\eta(d\tau)$ and let
\[
 g=\prod_{d\mid N}\eta_d^{r_d},\qquad r_d\in\Z,\quad r\ne0.
\]
We regard $N$ as the \emph{ambient level}. The least common multiple
of the indices in the support of $r$ may be smaller. We allow the
natural multiplier on $\Gamma_0(N)$ and take orders in the local
parameter $q^{1/h}$ after moving a cusp of width $h$ to infinity,
where $q=\exp(2\pi i\tau)$. Thus orders may be fractional.
Define
\[
             H_N(g)=\frac{24}{\sqrt N}\max_{\mathfrak a}
                            \ord_{\mathfrak a}(g).
\]
A simultaneous change $(N,g)\mapsto (s^2N,g(s\tau))$ preserves
$H_N(g)$. A pair is \emph{reduced} if it does not arise this way
with $s>1$.

\begin{thm}\label{th:height}
For holomorphic eta quotients the following statements hold.
\begin{enumerate}
\item For each real $X>0$ there are only finitely many reduced pairs
with $H_N(g)\le X$. They can be determined effectively.
\item $H_N(g)\ge1$, with equality if and only if $N=s^2$ and $g=\eta_s$.
If equality fails, then $H_N(g)\ge\sqrt2$.
\item The values of $H_N(g)$ up to and including $2$ are
\[
                       1,\quad\sqrt2,\quad 3/2,\quad\sqrt3,\quad 2 .
\]
There are twelve reduced pairs in this range.
\end{enumerate}
\end{thm}

The first two parts are proved without enumeration. The key estimate
uses the two outer rows on one side of a prime-power cusp-order
matrix. A difference of rows isolates a single slice of the exponent
vector. The eta quotient on the remaining primes given by this slice
can have poles. A uniform lower bound for \emph{signed} order vectors
allows the argument to continue.

In particular, the condition of Problem 13.5 implies $N\le576$.
The unique nonconstant quotient at $N=576$ is $\eta_{24}$.
An exact enumeration gives $6570$ pairs, representing $4871$
distinct functions up to constants. Requiring the two usual
congruences modulo $24$ gives $329$ pairs representing $277$
functions. Section~\ref{sec:enum} gives the conventions, the complete
per-level counts and the finite enumeration. The distinction matters
already at level $4$.

\subsection{The level of the lattice}
Write
\[
        N=m^2R,\quad R\text{ squarefree},\qquad B=mR .
\]
Here $B$ is the least positive integer with $N\mid B^2$.
No coprimality between $m$ and $R$ is assumed.
If $g$ has a simple zero at every cusp, it is necessarily
\begin{equation}\label{eq:product}
 G_N=\prod_{d\mid R}\eta_{md}^{\,a},\qquad
   a=\frac{24}{m\sigma_1(R)}\in\Z,\qquad
   \sigma_1(R)=\sum_{d\mid R}d .
\end{equation}
There are $28$ such levels. Set $K=2^{\omega(R)}a$, where $\omega$
counts distinct prime factors, and let $D$ be the positive squarefree
part of $\prod_{d\mid R}(md)^a$.

For a nondegenerate even lattice $L$ write $A=L'/L$ and
$Q(x)=(x,x)/2\bmod\Z$ on $A$. Let $N_L$ be the least positive
integer killing $Q$, and put $\sgn L=b^+(L)-b^-(L)$.
We use the scalar definition of \cite[\S11]{Bor00} throughout.
It allows $N_L$ to divide the ambient level. It does not require a
nonzero vector-valued induction.

\begin{thm}\label{th:reflection}
For each product \eqref{eq:product}, $1/G_N$ is reflective for $L$
at level $N$ if and only if
\begin{equation}\label{eq:criterion}
 \sgn L=-K,\qquad N_L\mid B,\qquad |\det L|=D u^2
                      \quad (u\in\Z_{>0}).
\end{equation}
The bound $B$ is attained in signature $(1,1+K)$.
On the lattices in \eqref{eq:criterion} the induction from
$G_N^{-1}\ve_0$ is nonzero if and only if $N$ is squarefree.
\end{thm}

The ten squarefree products also occur in Scheithauer's construction
from $M_{23}$ \cite[Theorem 10.2]{Sch06}. At the other eighteen levels
the scalar condition still has solutions. The induced form vanishes
for every one of them. We also give a test without assuming
reflectivity. Write $W$ for the largest divisor of $N$ supported
on the primes dividing $m$. With the weight and character fixed,
the induced form is nonzero if and only if $Q$ represents $-1/W$
(Theorem~\ref{th:ind}).

Theorem~\ref{th:cuspidal} treats all cuspidal quotients subject to
the bound of Problem 13.5. There are $38$ pairs after the two
congruences, of which $36$ admit a reflective reciprocal.
For the thirty classical products the result has a succinct form.
With the signature and determinant square class fixed by the
product, the lattice level must divide the least common multiple
of the active indices. This suffices for scalar reflectivity.
The induced form then survives exactly when their greatest common
divisor is one (Corollary~\ref{cor:thirty}).

\subsection{Class numbers}
Let $P_N(n)$ count integral isometry classes satisfying
\eqref{eq:criterion} with signature $(n,n+K)$, for $n\ge1$.
Write $\Omega(B)=\sum_p v_p(B)$.

\begin{thm}\label{th:class}
Each genus counted by $P_N(n)$ has one class. For all $n\ge1$,
$P_N(n)$ is a polynomial in $n$ of degree $\Omega(B)$.
Table~\ref{tab:polys} gives all $28$ polynomials.
In particular, there are $480$ pairs consisting of a product
\eqref{eq:product} and a Lorentzian isometry class for its reciprocal.
Exactly $115$ of these pairs have nonzero induction.
\end{thm}

The count is of pairs. A lattice occurring for different products is
counted once for each product. We prove eventual polynomiality for a
more general family of lattices and bound the start of the polynomial
range. Only a finite local calculation is then needed for the table.
In fact, eventual polynomiality holds for a fixed scalar form even
if we count only the classes for which it is reflective or for
which induction is nonzero (Theorem~\ref{th:generic}). The reason
is that duplicating a hyperbolic summand of the discriminant form
does not affect either test.

\begin{thm}\label{th:end}
For $N=576$ the criterion is $\sgn L=-1$, $N_L\mid24$ and
$|\det L|=6u^2$. The numbers of classes in signature $(n,n+1)$
of levels $12$ and $24$ are, respectively,
\begin{equation}\label{eq:end-count}
 \frac{(n+1)(2n^2+3n+2)}2,\qquad
 \frac{n(n+1)^2(2n+1)}2 .
\end{equation}
These formulas also hold for $n=0$. Every such lattice is an
orthogonal sum of one of nine explicit lattices of rank at most five
and planes $U(t)$ with $t\mid24$.
If only $\sgn L=-1$, $|\det L|=6u^2$ and $N_L\mid576$ are imposed,
the induction of $\eta_{24}^{-1}\ve_0$ is nonzero precisely when
$Q$ represents $-1/576$ in $\Q/\Z$.
\end{thm}

Theorems~\ref{th:reflection} and \ref{th:end} imply that every reflective class in this
case has zero induction. There is a sharp distinction in their
frequencies. Among all compatible integral classes in signature
$(n,n+1)$, the vanishing locus has order $n^7$ and the reflective
locus has order $n^4$, whereas the whole family has order $n^8$.
Corollary~\ref{cor:density} gives the constants.

Here $U(t)$ has Gram matrix $\sm0tt0$.
In particular $U\oplus\gen{-6}$ gives an affirmative answer to
Problem 13.7, and $U(8)\oplus\gen{-6}$ attains the bound $24$.
There are thirteen ternary classes. Section~\ref{sec:geo} gives a geometric consequence. Ten of these
classes can carry a genus-one fibration on a complex K3 surface.
For every such fibration, the relative Jacobian has N\'eron--Severi
lattice $U\oplus\gen{-6}$, and the multisection index depends only
on the determinant. The classification of ternary
lattices whose integral reflection groups have finite covolume
\cite{All} concerns a different condition on a lattice.
Our equivalence relation retains the integral scale, and our test
specifies the scalar modular form.

\subsection{Relation to earlier work}
The exponent estimates of Rouse and Webb \cite{RW} and the
finiteness and factorization theorems of Bhattacharya
\cite{BhaW,BhaH,BhaL,BhaF} give important precedents for the use of
cusp-order matrices. For example, finiteness for simple holomorphic
eta quotients of fixed weight involves irreducibility and primitivity
conditions. Here the weight is free, products are allowed, and the
dilation also changes the ambient level. We use the established
order matrix and its tensor decomposition. The bounds below concern
its action on integral vectors in the maximum norm.

Further background on eta products and division by cusp forms
can be found in \cite{Koh,Vos}. We include a direct
derivation of \eqref{eq:product} to fix the levels and multipliers.
Our analysis of this family concerns which lattices work, what
survives induction, and how the number of integral classes depends
on the signature. We have found no earlier explicit classification
for Problem 13.5 with the cusp convention above, or explicit answer
to Problem 13.7. We make no claim of priority for the individual
products or for the underlying lattices. The general formulas for the Weil
representation and for scalar-to-vector liftings are due to earlier
work \cite{Bor00,Sch09,Str13,Sch15,Str24}. In particular, cancellation
in induction is already mentioned in \cite[\S11]{Bor00}. The
criterion in Theorem~\ref{th:end} also decides the case of full
discriminant level, where a level comparison alone is insufficient.

Our classification concerns the scalar input on
the metaplectic group, even when it gives the zero vector-valued
form. In particular the class numbers below do not count
automorphic products.

\section{The first values of the normalized cusp order}
\label{sec:height}

\subsection{Orders and dilation}
Let $\mathcal D(N)$ denote the positive divisors of $N$. The width of
a cusp $a/c$ in lowest terms is $h_c=N/\gcd(N,c^2)$. We may use
representatives with $c\mid N$, and the order of an eta quotient
depends only on $c$. In column notation the formula of
\cite{Lig,Martin,BhaH} reads
\begin{equation}\label{eq:A}
 v_c=24\ord_{1/c}g,\qquad v=A_N r,\qquad
 A_N(c,d)=\frac{N\gcd(c,d)^2}{\gcd(c^2,N)d}.
\end{equation}
This formula also follows by moving $d a/c$ to infinity in the
transformation law of $\eta$. The leading exponent of $\eta_d$
in $q$ at $a/c$ is $\gcd(c,d)^2/(24d)$. Multiplication by $h_c$
gives the order used here.

The assumption that the indices divide $N$ loses no eta quotients
transforming at their natural weight by a scalar multiplier on
$\Gamma_0(N)$. Indeed, after the action of $S=\sm0{-1}10$ the
product is a constant times $\prod_d\eta(\tau/d)^{r_d}$.
After removing the leading monomial the first positive exponent is
$1/d_{\max}$ with coefficient $-r_{d_{\max}}$, where $d_{\max}$
is the largest index in the support. Translation by $N$ shows
$d_{\max}\mid N$. One may divide off this factor and repeat.

With the divisors in product order, $A_N=\bigotimes_{p^\nu\Vert N}
A_{p^\nu}$, where the rows and columns of a prime-power factor are
numbered from $0$ to $\nu$ and
\begin{equation}\label{eq:localA}
 A_{p^\nu}(i,j)=p^{\nu+2\min(i,j)-\min(2i,\nu)-j}.
\end{equation}
In particular $A_N$ is integral and invertible. To see invertibility,
remove the row factors $p^{\max(i,\nu-i)}$ in \eqref{eq:localA}.
The remaining matrix is $(p^{-|i-j|})_{i,j}$. For $\nu\ge1$
its inverse, multiplied by $p^2-1$, is tridiagonal with outer
diagonal entries $p^2$, inner diagonal entries $p^2+1$, and
off-diagonal entries $-p$.

\begin{lem}\label{lem:reduce}
The change $(N,g)\mapsto(s^2N,g(s\tau))$ multiplies both the maximum
and the minimum of $A_Nr$ by $s$. Each pair has a unique reduced
pair, obtained by removing
\[
                 s=\gcd_{r_d\ne0}\gcd(d,N/d).
\]
\end{lem}
\begin{proof}
For $s=p$ replace $\nu$ by $\nu+2$ and each active $j$ by $j+1$.
In the rows $1,\ldots,\nu+1$ the entries are $p$ times the old
entries at $i-1$. The two outer rows repeat their neighbors.
This also holds when $\nu=0$. Iteration proves the first assertion.
A dilation by $s$ can be removed precisely when $s\mid d$ and
$s\mid N/d$ for every active $d$. This proves uniqueness.
\end{proof}

\subsection{An estimate without holomorphy}
For an integral column $r\ne0$ define
\[
                 M_N(r)=N^{-1/2}\|A_Nr\|_\infty .
\]
We will apply a bound on $M_N$ to slices which can have both signs.

\begin{lem}\label{lem:signed}
For all integral $r\ne0$ one has
\[
                        M_N(r)\ge\frac1{\sqrt{\gcd(N,2)}}.
\]
Both constants are best possible.
\end{lem}
\begin{proof}
Induct on $N$, starting with $A_1=(1)$. Dilation can be removed
by Lemma~\ref{lem:reduce}, since the right hand side can only increase
on passage to a divisor. For a reduced pair write $N=p^\nu M$,
$p\nmid M$. Write $r_j$ for the slice indexed by $v_p(d)=j$
and $v_i$ for the corresponding row slice of $A_Nr$.
At least one of $r_0,r_\nu$ is nonzero. Reversing the local rows
and columns if necessary, we may suppose $r_0\ne0$.
Formula \eqref{eq:localA} gives
\begin{align}
 v_0-p^{-1}v_1&=p(1-p^{-2}) A_Mr_0 &&(\nu=1),\label{eq:one}\\
 v_0-v_1&=p^\nu(1-p^{-2}) A_Mr_0 &&(\nu\ge2).\label{eq:two}
\end{align}
Indeed, every column other than the first cancels. Consequently
\[
 M_N(r)\ge M_M(r_0)
 \begin{cases}
 (p-1)/\sqrt p,&\nu=1,\\
 p^{\nu/2}(1-p^{-2})/2,&\nu\ge2 .
 \end{cases}
\]
Both factors are at least one for odd $p$. For $p=2$ they are at
least $1/\sqrt2$, and $M$ is then odd. Equality in the asserted
bounds occurs at $N=1$ with $r=(1)$ and at $N=2$ with $r=(1,-1)$.
\end{proof}

\begin{prop}\label{prop:localbound}
For a reduced holomorphic pair and every $p^\nu\Vert N$,
\begin{equation}\label{eq:localb}
 H_N(g)\ \ge\ \frac{p^{\nu/2}(1-p^{-2})}{\sqrt{\gcd(2,N/p^\nu)}} .
\end{equation}
\end{prop}
\begin{proof}
The entries of $v_0,v_1$ in \eqref{eq:one} and \eqref{eq:two}
lie in $[0,\sqrt N H_N(g)]$. Both differences have absolute value
at most $\sqrt N H_N(g)$ in every coordinate. Apply
Lemma~\ref{lem:signed} to $r_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:height}, parts (1) and (2)]
If $H_N(g)\le X$ and the pair is reduced, \eqref{eq:localb} gives
$p^\nu\le 32X^2/9$ for each prime power exactly dividing $N$.
In particular $N$ divides the least common multiple of the positive
integers up to $32X^2/9$, with empty least common multiple $1$.
For fixed $N$, the integer vector $v$ is bounded and determines $r$.
This proves the finiteness assertion.

Suppose now $H_N(g)<\sqrt2$ and remove the common dilation.
A prime $p\ge5$ is impossible since
$\sqrt{5/2}(1-5^{-2})>\sqrt2$. Neither $4$ nor $9$ can divide $N$,
so $N$ divides $6$. For $N=2,3,6$, each column of $A_N$ sums to
$3,4,12$, respectively. The integral entries of $v$ are at most
$1,2,3$, respectively. Their sum is a positive multiple of the
column sum. At $N=2$ this is impossible. At $N=3,6$ it forces $v$
to be constant, equal to $2,3$, respectively. The row sums equal
the column sums, so the unique $r$ would be nonintegral. At $N=1$
the only possibility is $r=(1)$. Dilation gives exactly the stated
equality cases. The pair $(2,\eta_1)$ realizes the gap endpoint.
\end{proof}

\subsection{The first twelve pairs}
For a holomorphic quotient at ambient level $N$ with
$A_Nr\le T\one$ write $W=A_N^{-1}$. Then
\begin{equation}\label{eq:box}
 \left\lceil T\sum_{W_{dc}<0}W_{dc}\right\rceil
 \le r_d\le
 \left\lfloor T\sum_{W_{dc}>0}W_{dc}\right\rfloor .
\end{equation}
The inequalities follow by optimizing one linear functional at a
time on $[0,T]^{\mathcal D(N)}$.

\begin{proof}[Proof of Theorem~\ref{th:height}, part (3)]
At height at most $2$, \eqref{eq:localb} shows that the reduced level
divides $2^2 3^2 5\cdot7=1260$. The following small finite check
completes the proof. In each row of the table, the coordinates
of $r$ are ordered by increasing divisor.
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
$N$& $H_N$ & $r$\\ \midrule
1&1&$(1)$\\
2&$\sqrt2$&$(1,0),(0,1)$\\
4&$3/2$&$(-1,2,0),(1,-1,1),(0,2,-1)$\\
3&$\sqrt3$&$(1,0),(0,1)$\\
1&2&$(2)$\\
4&2&$(1,0,0),(0,0,1),(-1,3,-1)$\\
\bottomrule
\end{tabular}
\end{center}
For each $N\mid1260$, put $T=\lfloor2\sqrt N\rfloor$.
The integral solutions of $0\le A_Nr\le T\one$ in the finite
box \eqref{eq:box} with $r\ne0$ and
$\gcd_{r_d\ne0}\gcd(d,N/d)=1$ are precisely the twelve vectors
displayed above, by direct enumeration.
\end{proof}

\begin{cor}\label{cor:large}
If $g$ is holomorphic, all its local orders are at most one,
and $N>288$, then
$N=s^2$ and $g=\eta_s$ with $17\le s\le24$.
For $N=288$ the only possibilities are $\eta_{12}$ and $\eta_{24}$.
\end{cor}
\begin{proof}
The assumption gives $H_N(g)\le24/\sqrt N$. Apply the gap theorem
and the row of the table with height $\sqrt2$.
\end{proof}

\section{A finite classification for Problem 13.5}\label{sec:enum}
An eta quotient has no zeros or poles in $\HH$. Thus the problem,
in the local parameter convention of Section~\ref{sec:intro}, is
exactly the integral system
\begin{equation}\label{eq:cube}
        0\le A_Nr\le24\one,\qquad r\ne0.
\end{equation}
We separate three conventions, since they give different counts.
In column A of Table~\ref{tab:eta} we impose only \eqref{eq:cube}.
In column B we additionally require
\begin{equation}\label{eq:newman}
    \sum_{d\mid N}d r_d\equiv\sum_{d\mid N}(N/d) r_d
                         \equiv0\pmod{24}.
\end{equation}
These are the two congruences in the eta-quotient criterion of
\cite[Theorem 6.2]{Bor00}. They require integral orders at
$\infty$ and $0$. Column C requires integral orders at every cusp.
In \cite[\S12]{Bor00} the level-six example lists fifteen nonconstant
quotients and the level-twelve discussion explicitly includes
fractional orders. At level four the $19$ entries of column B
include four with order $3/4$ at $1/2$. The other $15$ correspond,
upon inversion, to the list in \cite[\S12, $N=4$]{Bor00}, where
the four exceptions are discussed separately.

\begin{thm}\label{th:enum}
The counts for the three conventions are as follows.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
& A & B & C\\ \midrule
Ambient levels with solutions &68&36&36\\
Pairs $(N,r)$ &6570&329&237\\
Distinct quotients &4871&277&207\\
\bottomrule
\end{tabular}
\end{center}
The pair counts by level are given in Table~\ref{tab:eta}.
The nonzero constants contribute one further function up to scaling,
available at every level.
\end{thm}
\begin{proof}
By Theorem~\ref{th:height} it suffices to examine $1\le N\le576$.
With $T=24$, the bounds \eqref{eq:box} force $r=0$ at all but
$98$ levels. At each remaining level the set of solutions is
\[
 \left(A_N^{-1}[0,24]^{\mathcal D(N)}\cap\Z^{\mathcal D(N)}\right)
       \setminus\{0\}.
\]
Exact enumeration of these finite sets gives the $68$ nonempty
levels in Table~\ref{tab:eta}. For column B the two endpoint
coordinates of $A_Nr$ belong to $\{0,24\}$, and for column C
every coordinate belongs to this set.

\begin{table}[tb]
\caption{Nonempty levels in \eqref{eq:cube}. Columns A, B and C
count exponent vectors with the restrictions in Section~\ref{sec:enum}.}
\label{tab:eta}
\centering\footnotesize
\setlength{\tabcolsep}{2.9pt}
\begin{tabular}{@{}rrrr@{\quad}rrrr@{\quad}rrrr@{\quad}rrrr@{}}
\toprule
$N$&A&B&C&$N$&A&B&C&$N$&A&B&C&$N$&A&B&C\\\midrule
1 & 24 & 1 & 1 & 18 & 278 & 20 & 20 & 49 & 3 & 0 & 0 & 162 & 2 & 0 & 0\\
2 & 208 & 3 & 3 & 19 & 3 & 0 & 0 & 50 & 7 & 0 & 0 & 169 & 1 & 0 & 0\\
3 & 78 & 3 & 3 & 20 & 92 & 5 & 1 & 54 & 12 & 0 & 0 & 192 & 2 & 0 & 0\\
4 & 876 & 19 & 7 & 21 & 8 & 0 & 0 & 63 & 3 & 1 & 1 & 196 & 4 & 0 & 0\\
5 & 26 & 3 & 3 & 22 & 8 & 0 & 0 & 64 & 29 & 7 & 7 & 200 & 2 & 0 & 0\\
6 & 700 & 15 & 15 & 23 & 3 & 1 & 1 & 72 & 23 & 0 & 0 & 225 & 1 & 0 & 0\\
7 & 15 & 1 & 1 & 24 & 381 & 23 & 19 & 75 & 3 & 0 & 0 & 242 & 2 & 0 & 0\\
8 & 936 & 35 & 15 & 25 & 6 & 2 & 2 & 80 & 3 & 1 & 1 & 256 & 4 & 3 & 3\\
9 & 84 & 7 & 7 & 27 & 14 & 3 & 3 & 81 & 4 & 2 & 2 & 288 & 2 & 0 & 0\\
10 & 79 & 4 & 4 & 28 & 24 & 3 & 3 & 96 & 4 & 0 & 0 & 289 & 1 & 0 & 0\\
11 & 8 & 1 & 1 & 30 & 4 & 4 & 4 & 98 & 5 & 0 & 0 & 324 & 1 & 0 & 0\\
12 & 1599 & 55 & 31 & 32 & 92 & 15 & 15 & 100 & 8 & 0 & 0 & 361 & 1 & 0 & 0\\
13 & 3 & 0 & 0 & 36 & 224 & 23 & 13 & 108 & 9 & 3 & 1 & 400 & 1 & 0 & 0\\
14 & 35 & 3 & 3 & 40 & 8 & 0 & 0 & 121 & 2 & 0 & 0 & 441 & 1 & 0 & 0\\
15 & 17 & 3 & 3 & 44 & 3 & 1 & 1 & 128 & 9 & 3 & 3 & 484 & 1 & 0 & 0\\
16 & 518 & 47 & 31 & 45 & 3 & 0 & 0 & 144 & 8 & 1 & 1 & 529 & 1 & 0 & 0\\
17 & 3 & 0 & 0 & 48 & 48 & 7 & 7 & 147 & 2 & 0 & 0 & 576 & 1 & 1 & 1\\
\bottomrule
\end{tabular}
\end{table}

Two pairs give the same function up to scaling if and only if
their nonzero exponents agree at every index, with missing indices
assigned exponent zero. Indeed, if $d$ is the least index where
they differ, the coefficient of $q^d$ in the quotient after removal
of its leading monomial is the negative of that difference.
Identifying equal exponent lists gives $4871$, $277$ and $207$
distinct functions in columns A, B and C, respectively.
\end{proof}

\subsection{One-dimensional spaces}
For the weight $k$ and natural multiplier $\chi$ of an entry $g$
in column A, let $D_1$ and $D_0$ denote the reduced divisors of
cusps of order one and zero, respectively, on the compact curve
$X_0(N)$. Division by $g$ gives isomorphisms
\[
  \begin{aligned}
  M_k(\GG(N),\chi)&\simeq H^0(X_0(N),\mathcal O(D_1)),\\
  S_k(\GG(N),\chi)&\simeq H^0(X_0(N),\mathcal O(-D_0)).
 \end{aligned}
\]
Indeed the quotient is a function of weight zero, and its orders
are integers. For holomorphic forms a pole is allowed only where
$g$ has order one. For cusp forms the quotient is holomorphic
everywhere and must vanish at the cusps where $g$ has order zero.
Conversely these conditions suffice.

In particular $D_1=0$ implies $\dim M_k=1$ and $D_0=0$ implies
$\dim S_k=1$. These two tests hold for $5040$ and $5082$ pairs
respectively, representing $3827$ and $3838$ functions, with
$4371$ distinct functions in the union. The counts follow by
selecting vectors with $\max v_c<24$ or $\min v_c>0$ in \eqref{eq:cube}. Both tests persist on descent to the least common multiple
of the active indices, since passing to a subgroup multiplies
local orders by ramification indices and each cusp has a preimage.

\subsection{The constant order vector}
Suppose $A_Nr=24\one$. At $p^{2b}$ the column of index $b$ is
constant with value $p^b$. At $p^{2b+1}$ the columns of indices
$b,b+1$ sum to the constant $p^b(p+1)$. Tensoring these identities
and using invertibility gives exactly \eqref{eq:product}.
Thus $m\sigma_1(R)\mid24$. The possibilities are
\begin{equation}\label{eq:R}
\begin{array}{c|rrrrrrrrrr}
 R&1&2&3&5&6&7&11&14&15&23\\ \hline
 24/\sigma_1(R)&24&8&6&4&2&3&2&1&1&1 .
\end{array}
\end{equation}
Indeed, $p+1\mid24$ for each $p\mid R$, and the product of these
integers must divide $24$. Taking all divisors $m$ of the second
row gives the $28$ levels without using the enumeration.

The reciprocal $G_N^{-1}$ has leading term $q^{-1}$ at infinity
and just one negative term at every cusp. More intrinsically, it
spans the space of forms of its weight and multiplier that are
holomorphic on $\HH$ and have at most simple poles at the cusps.
Multiplication by $G_N$ gives a holomorphic function on the compact
modular curve, hence a constant. This uniqueness explains why the
constant order vector is particularly useful for the lattice problem.

\section{Reflectivity at a single cusp}\label{sec:reflect}

Write $\ee(x)=\exp(2\pi i x)$, let $b$ be the polarization of $Q$,
and denote by $\GG(N)$ the preimage of $\Gamma_0(N)$ in
$\Mp_2(\Z)$. We take the usual lifts of $T=\sm1101$ and
$S=\sm0{-1}10$, with square roots $1$ and $\sqrt{\tau}$,
respectively. Our convention for the Weil representation is
\begin{align*}
 \rho(T)\ve_\delta&=\ee(Q(\delta))\ve_\delta,\\
 \rho(S)\ve_\delta&=\frac{\ee(-\sgn L/8)}{\sqrt{|A|}}
             \sum_{x\in A}\ee(-b(x,\delta))\ve_x .
\end{align*}
We refer to \cite{Bor00,Sch09,Str13} for the transformation
formulas, allowing for the use of the dual convention.
If $N_L\mid N$, the line $\C\ve_0$ is stable under $\GG(N)$.
Write $\chi_L$ for its character. A scalar form $f$ is called
compatible here if its weight is $\sgn L/2$ and
$f|\gamma=\chi_L(\gamma)f$ for $\gamma\in\GG(N)$.

For $c\in\Z$ set
\[
 A[c]=\ker(c:A\to A),\quad
 A^{c*}=\{\delta\in A:b(x,\delta)=cQ(x)\ \text{for all }x\in A[c]\}.
\]
The second set is a coset of $cA$. In the definition of
\cite[\S11]{Bor00} a term $q^{-1/l}$ at $a/c$, with $l$ a positive
integer, is reflective if
\begin{equation}\label{eq:sing}
 \delta\in A^{c*},\quad Q(\delta)=-1/l\quad\Longrightarrow\quad
 l\delta=0 .
\end{equation}
Values of $Q$ are always taken in $\Q/\Z$.
A compatible form holomorphic on $\HH$ is reflective when its
principal parts at the cusps consist of such terms.

\begin{lem}\label{lem:gauss}
For $u(c)=ST^{-c}S^{-1}$ one has
$\supp(\rho(u(c))^{-1}\ve_0)=A^{c*}$.
\end{lem}
\begin{proof}
The coefficient at $\delta$, multiplied by $|A|$, is
$\sum_{x\in A}\ee(cQ(x)-b(x,\delta))$. Its squared absolute value is
\[
             |A|\sum_{y\in A[c]}\ee(cQ(y)-b(y,\delta)).
\]
Indeed, on writing the two summation variables as $x+y,x$,
orthogonality in $x$ imposes $cy=0$. The last sum is a character
sum on $A[c]$. It equals $|A[c]|$ on $A^{c*}$ and zero elsewhere.
This is the Gauss sum argument of \cite[Lemmas 3.1 and 3.2]{Bor00}.
Nondegeneracy gives $A[c]^\perp=cA$.
\end{proof}

\begin{prop}\label{prop:one}
Let $N$ be any positive integer and let $B$ be the least positive
integer with $N\mid B^2$. Suppose $N_L\mid N$ and $f$ is compatible,
holomorphic on $\HH$, with principal part at each cusp $a/c$ either
zero or a nonzero multiple of $q^{-1/h_c}$. Suppose $f$ has a pole
at $1/B$. The following are equivalent.
\begin{enumerate}
\item The pole at $1/B$ is reflective.
\item $N_L\mid B$.
\item $f$ is reflective.
\end{enumerate}
\end{prop}
\begin{proof}
Put $g=u(B)$. The width at $1/B$ is one, so
$\gamma=gTg^{-1}\in\GG(N)$. Comparing the coefficient of $q^{-1}$
in $(f|g)|T=\chi_L(\gamma)f|g$ gives $\chi_L(\gamma)=1$.
Consequently $v=\rho(g)^{-1}\ve_0$ is fixed by $\rho(T)$.
Every element of its support is isotropic. By Lemma~\ref{lem:gauss}
and \eqref{eq:sing} with $l=1$, condition (1) gives $A^{B*}=\{0\}$.
Its translation group is $BA$, so $BA=0$. Now $A[B]=A$, and
$0\in A^{B*}$ says precisely that $BQ=0$. This proves (2).

For the converse, $B\mid ch_c$ at every cusp. Indeed the valuation of
$ch_c$ at $p$ is $\max(v_p(c),v_p(N)-v_p(c))$. Condition (2)
implies both $BA=0$ and $BQ=0$. For $\delta\in A^{c*}$ and $x\in A$
we have $h_cx\in A[c]$ and
\[
 b(x,h_c\delta)=b(h_cx,\delta)=cQ(h_cx)=ch_c^2Q(x)=0 .
\]
Thus $h_c\delta=0$, proving (3). The final implication is immediate.
\end{proof}

The character hypothesis is essential to the argument.
For example, if $N=4$, $A=\Z/2$ and $Q(1)=1/4$, then $A^{2*}=\{1\}$.
A formal $q^{-1}$ at $1/2$ passes \eqref{eq:sing} vacuously,
although the discriminant level is $4$.

\begin{lem}\label{lem:character}
Suppose $N_L\mid N$ and $\sgn L=-K$. Then $f=G_N^{-1}$ is
compatible if and only if $|\det L|=Du^2$ for a positive integer $u$.
\end{lem}
\begin{proof}
The two sums in \eqref{eq:newman} for $f$ are both $-24$.
The square condition in \cite[Theorem 6.2]{Bor00} is that
$|A|\prod_{d\mid R}(md)^a$ be a rational square. This proves
sufficiency by the formula for $\chi_L$ in
\cite[Theorem 5.4]{Bor00}.

For necessity one can compare the two character formulas directly.
Take a positive integer $z\equiv1\bmod4$ prime to $N$, choose
$xz\equiv1\bmod N^2$, and use the matrix
$\sm x{(xz-1)/N}Nz$. In the eta character formula use
$\prod_{d\mid R}(md)^a$ in place of the auxiliary group order.
The weights agree, and the ratio of the two characters on this lift
is the Jacobi symbol
\[
                         \left(\frac{D|A|}{z}\right).
\]
All primes dividing $D|A|$ divide $N$. Quadratic reciprocity and
the Chinese remainder theorem allow the quadratic residue signs
at the odd primes to be chosen independently, and $z\equiv1,5\bmod8$
give the two signs at $2$. If the ratio is always one, all valuations
of $D|A|$ are even.
\end{proof}

\subsection{Induction}
We use the unaveraged sum
\begin{equation}\label{eq:ind}
 F_{N,L}=\sum_{g\in\GG(N)\backslash\Mp_2(\Z)}
                    (G_N^{-1}|_{-K/2}g)\rho(g)^{-1}\ve_0 .
\end{equation}
Assume compatibility. Factor the sum through $\GG(B)$.
Representatives for $\GG(N)\backslash\GG(B)$ are $u(Bj)$,
$0\le j<m$. They are distinct by their lower left entries and
the index is $m$, since $B$ and $N$ have the same prime divisors.
For $s\mid B$, applying the eta transformation to $s\tau$ gives
$\eta_s|_{1/2}u(Bj)=\ee(-Bj/(24s))\eta_s$. Here the lift has
factor $\sqrt{Bj\tau+1}$, as follows by composing the lifts of
$S,T,S^{-1}$. Thus
\begin{equation}\label{eq:phase}
 G_N^{-1}|u(Bj)=\ee\left(\frac{aj}{24}
                       \sum_{d\mid R}\frac{B}{md}\right)G_N^{-1}
                  =\ee(j/m)G_N^{-1}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:reflection}]
The weight gives $\sgn L=-K$. Lemma~\ref{lem:character} and
Proposition~\ref{prop:one} prove the equivalence, since $G_N$ has
order one at every cusp. When $N_L\mid B$, $\rho(T)^B=1$ and hence
$\rho(u(Bj))=1$. The inner sum of \eqref{eq:ind} vanishes by
\eqref{eq:phase} if $m>1$. If $m=1$, the only cusp of width one is
$\infty$. Its single coset contributes $q^{-1}\ve_0$, which cannot
cancel.

For sharpness take $L=U(B)\oplus F(-1)$ with $F$ given in
Table~\ref{tab:polys}. Here $X(t)$ denotes scaling the bilinear
form of $X$ by $t$. The letters $A_i,D_i,E_i$ in this table denote
positive definite root lattices, exponents denote orthogonal sums,
and
\[
       J_p=\begin{pmatrix}2&1\\1&(p+1)/2\end{pmatrix}
                       \qquad (p=7,11,23).
\]
The ranks of $F$ are $K$, the squarefree parts of their determinants
are $D$, and their levels divide $B$. For example $J_p$ has determinant
and level $p$, while $D_4$ has determinant $4$ and level $2$.
All entries can be checked by requiring $B$ times the inverse Gram
matrix to be even integral. Since $U(B)$ has level $B$ and
determinant $-B^2$, the claim follows.
\end{proof}

\section{Counting genera as the signature varies}\label{sec:genera}

\begin{table}[tbp]
\caption{The $28$ levels. The lattice $U(B)\oplus F(-1)$ attains the
level bound. The last column gives $P_N(n)=\sum_i c_i\binom{n-1}{i}$.}
\label{tab:polys}
\centering\small
\begin{tabular}{@{}rrrrll@{}}
\toprule
$N$&$B$&$K$&$D$&$F$&$(c_0,\ldots,c_{\Omega(B)})$\\\midrule
1&1&24&1&$E_8^3$&$(1)$\\
2&2&16&1&$E_8^2$&$(10,1)$\\
3&3&12&1&$A_2^6$&$(6,1)$\\
4&2&12&1&$D_4^3$&$(6,1)$\\
5&5&8&1&$E_8$&$(6,1)$\\
6&6&8&1&$E_8$&$(52,22,4)$\\
7&7&6&7&$A_6$&$(4,1)$\\
8&4&8&1&$E_8$&$(46,18,3)$\\
9&3&8&1&$E_8$&$(6,1)$\\
11&11&4&1&$J_{11}^2$&$(2,1)$\\
12&6&6&3&$E_6$&$(32,18,4)$\\
14&14&4&1&$D_4$&$(16,14,4)$\\
15&15&4&1&$A_2^2$&$(16,14,4)$\\
16&4&6&1&$A_1^6$&$(10,5,1)$\\
20&10&4&1&$D_4$&$(16,14,4)$\\
23&23&2&23&$J_{23}$&$(2,1)$\\
24&12&4&1&$D_4$&$(74,109,72,18)$\\
27&9&4&1&$A_2^2$&$(12,12,4)$\\
32&8&4&1&$D_4$&$(36,54,36,9)$\\
36&6&4&1&$D_4$&$(16,14,4)$\\
44&22&2&11&$J_{11}$&$(8,10,4)$\\
63&21&2&7&$J_7$&$(8,10,4)$\\
64&8&3&2&$A_1^3$&$(12,18,12,3)$\\
80&20&2&5&$\gen{2,10}$&$(12,24,20,6)$\\
108&18&2&3&$A_2$&$(32,76,72,24)$\\
128&16&2&2&$\gen{2,4}$&$(14,36,44,26,6)$\\
144&12&2&1&$A_1^2$&$(12,24,20,6)$\\
576&24&1&6&$\gen{6}$&$(13,56,101,81,24)$\\
\bottomrule
\end{tabular}
\end{table}

We first allow $B,K$ to be arbitrary positive integers and $D$ to
be a positive squarefree integer supported on the primes dividing
$B$. Let $g_{B,K,D}(n)$ be the number of genera of even lattices of
signature $(n,n+K)$, level dividing $B$ and absolute determinant in
$D(\Q^\times)^2$. The determinant is allowed to vary. The level
bound restricts its possible valuations at any fixed rank.

\begin{thm}\label{th:stable}
Suppose this family is nonempty for some $n\ge1$. Then
$g_{B,K,D}(n)$ agrees with a polynomial of degree exactly $\Omega(B)$
for
\begin{equation}\label{eq:threshold}
                  n\ge h=\max\{1,v_2(B)-\lceil K/2\rceil\}.
\end{equation}
For all sufficiently large $n$ the same polynomial counts integral
isometry classes.
\end{thm}

\subsection{Local data}
We use the integral Jordan
symbols of \cite[Ch.~15]{CS} and the equivalence rules of \cite{AGM}.
The scale-one constituent is included. Put
\[
                    r=2n+K,\qquad \Delta=(-1)^{n+K}D .
\]
At a prime $p\mid 2B$ put $e=v_p(B)$. Write $r_i$ for the rank of
the constituent of scale $p^i$, $0\le i\le e$. Choose
\begin{equation}\label{eq:localdim}
 \sum_i r_i=r,\qquad d_p=\sum_i i r_i\equiv v_p(D)\pmod2 .
\end{equation}
The product of the unit determinants must have square class
$\Delta/p^{v_p(D)}$ in $\Z_p^\times$. This condition is independent
of the even increments in the valuations at other primes.
The actual determinant will be $(-1)^{n+K}\prod_{p\mid2B}p^{d_p}$.
At the other primes the unique unimodular lattice with this determinant
square class is understood.

For odd $p$ each nonempty constituent has two choices, indexed by
$\eps_i\in\{0,1\}$, with unit determinant of Legendre sign
$(-1)^{\eps_i}$. Empty constituents always have $\eps_i=0$.
Record the $p$-excess
\begin{equation}\label{eq:excess}
             E_p=\sum_i(p^i-1)r_i+4\sum_{i\ {\rm odd}}\eps_i
                        \pmod8 .
\end{equation}

At $2$ each nonempty constituent has a unimodular part of type I
(odd) or II (even). Scales $1$ and $2^e$ must be of type II when
present, by evenness and the level bound, respectively. A type II
constituent has even rank and subscript $t_i=0$. Both signs occur
in each positive even rank. A type I constituent can be diagonalized
over $\Z_2$, and $t_i$ is the sum modulo $8$ of its odd diagonal
units. Its sign $(-1)^{\eps_i}$ is the Kronecker symbol of $2$
against its unit determinant. With $t_i=0$ also for empty constituents,
the unit determinant and oddity of the lattice at $2$ are
\begin{equation}\label{eq:dyad}
 U_2=(-1)^{(r-\sum_i t_i)/2}5^{\sum_i\eps_i}\bmod8,\qquad
 O_2=\sum_i t_i+4\sum_{i\ {\rm odd}}\eps_i\bmod8 .
\end{equation}
For example the determinant formula follows on the four odd units
and the even planes $U$ and $A_2$, and is multiplicative.
The existence criterion for a genus is the determinant condition
above, local realizability, and the oddity formula
\begin{equation}\label{eq:oddity}
                         -K+\sum_{p\ {\rm odd}}E_p=O_2\pmod8
\end{equation}
of \cite[Ch.~15, (30) and Theorem 11]{CS}.

For clarity we give the quotient by local equivalence at $2$.
Fuse subscripts by taking their sum in each maximal run of
consecutive type I scales, called a compartment.
The following moves reverse the signs at two nonempty scales and add
$4$ once to the subscript of each compartment involved.
\begin{enumerate}
\item The scales are adjacent and their types differ.
\item Both are type I and adjacent, and their compartment has
dimension greater than two or subscript $\pm2\bmod8$.
\item Both are type I and separated by a single absent scale.
\end{enumerate}
The connected components under these moves are exactly the
isometry classes \cite[Lemma 6.1 and Theorems 6.2, 6.3]{AGM}.
In particular the sign of a type II term need not be an invariant
by itself.

\subsection{Proof of polynomiality}
\begin{proof}[Proof of Theorem~\ref{th:stable}]
At each prime partition the possible ranks and types at each scale
into finitely many alternatives. At an odd prime use
\[
                       0,\qquad 1+2l,\qquad 2+2l \quad(l\ge0).
\]
At $2$ use zero, type II of rank $2+2l$, or type I of rank
$1,2,3+2l,4+2l$, respecting the endpoint restrictions.
Call those choices involving $l$ variable. Fix one such pattern
at every prime, and at a given prime let $q_0$ be the number of
variable constituents and $r_0$ the sum of the minimal ranks.
After the parity tests in \eqref{eq:localdim} we have to distribute
\[
                        b=n+(K-r_0)/2
\]
increments among these $q_0$ constituents.

For a fixed pattern the number of symbols with any prescribed excess
or oddity and the required determinant is independent of the
distribution and of $n$, whenever the distribution exists. To see
this, increase a variable rank by two by adjoining a plane $U(p^i)$.
The unit determinant changes by $-1$, exactly the change in
$\Delta$ when $n$ increases by one. At an odd prime the sign is
multiplied by the Legendre symbol of $-1$. The change in
\eqref{eq:excess} is zero modulo $8$, and the sign change gives
a bijection. At $2$ the signs and subscripts are unchanged.
For type I in rank at least three every sign and every subscript
of the correct parity occur. This follows by listing the sums and
products of three and four units from $\{1,3,5,7\}$, and then
adjoining pairs $1,-1$. The moves above are unchanged, since no
compartment changes its status relative to dimension two.
This gives a bijection of the local classes. Equivalently one
can count at the minimal ranks with the unit determinant adjusted
by $(-1)^b$, which cancels the dependence on $n$.

For $q_0>0$ the multiplicity of the pattern at this prime is
\begin{equation}\label{eq:poly}
                         \binom{b+q_0-1}{q_0-1}
\end{equation}
when $b\ge0$. The same polynomial gives zero for $1-q_0\le b<0$.
At an odd prime $r_0\le2q_0$. At $2$,
$r_0\le2q_0+2\max(0,e-1)$, since each interior scale costs at most
two extra dimensions. In the range \eqref{eq:threshold} these
bounds give $b\ge1-q_0$, using integrality of $b$. Patterns with
$q_0=0$ cannot occur there. Thus at every prime the count in each
residue class of excess or oddity is a polynomial of degree at most
$q_0-1\le e$. Multiply the local polynomials and sum over the
residue classes satisfying \eqref{eq:oddity}. The degree is at most
$\Omega(B)$.

For the reverse inequality, fix one lattice in the family at $n_0$
and adjoin $l$ planes $U(t)$ with $t\mid B$. For each $p\mid B$
choose independently the numbers of these planes with
$v_p(t)=0,\ldots,v_p(B)$. Any such choices can be realized together
by putting the lists of valuations in parallel and taking products
of prime powers column by column. Different choices change at least
one Jordan rank. Thus at $n_0+l$ there are at least
\[
                         \prod_{p\mid B}\binom{l+v_p(B)}{v_p(B)}
\]
genera. This proves the degree assertion.

Finally, by \cite[Ch.~15, Theorem 19]{CS}, an indefinite integral
lattice of rank at least three with more than one class in its genus
must admit a diagonalization at some place with distinct valuations
of the diagonal entries, using signs at the real place. There are
at most $v_p(B)+1$ valuations at an odd prime. At $2$ a diagonal
entry $2^iu$ with $u$ a unit must satisfy $1\le i\le v_2(B)-1$,
since the level of this line at $2$ is $2^{i+1}$. At the real
place there are only two signs. These bounds exclude more than
one class in sufficiently large rank.
\end{proof}

\subsection{The leading coefficient}

The leading term has a local formula which bypasses interpolation.
Write $e_p=v_p(B)$, $e=e_2$, $d=v_2(D)$ and $D_o=D/2^d$.
Use the empty product convention.

\begin{prop}\label{prop:leading}
For a nonempty family in Theorem~\ref{th:stable} the leading
coefficient of the genus polynomial is
\begin{equation}\label{eq:leading}
       \frac{\mathcal D_2}{\prod_{p\mid B}e_p!}
                  \prod_{\substack{p\mid B\\p>2}}2^{2e_p-1}.
\end{equation}
If $e=0$ then $\mathcal D_2=1$ for $B=1$ and $\mathcal D_2=1/2$
otherwise. For $e>0$ use a string of $e+1$ types indexed from $0$
to $e$, with endpoints II. Mark each type I position as having odd
or even rank. Write $\alpha_i=1$ for an odd rank and $0$ otherwise.
Retain just the strings satisfying
\[
           \sum_i\alpha_i\equiv K,\qquad
           \sum_i i\alpha_i\equiv d\pmod2 .
\]
Then $\mathcal D_2$ is the sum of the following contributions.
\begin{enumerate}
\item If there are $c>0$ runs of type I and $h'$ adjacent pairs of
type II positions, contribute $2^{h'}4^{c-1}$.
\item The all-II string contributes $2^{e-1}$ if
$K\equiv D_o-1\bmod4$ and zero otherwise.
\end{enumerate}
In particular, for odd $B>1$ the leading coefficient is independent
of the signature difference and the determinant square class whenever
the family is nonempty.
\end{prop}

\begin{proof}
Only patterns having all $e_p+1$ ranks variable at every prime
contribute in top degree. Each contributes $1/e_p!$ locally
before counting symbols. At an odd prime dividing $B$ the two
parity constraints in \eqref{eq:localdim} are independent, giving
$2^{e_p-1}$ choices of rank parities. For each there are $2^{e_p}$
sign choices after the determinant test. The excess is
$(p-1)v_p(D)$ modulo $4$, and its two possible residues modulo $8$
occur equally often, by changing the signs at indices zero and one
together. Thus the oddity required at $2$ is
\[
                      O=-K+D_o-1\bmod4 .
\]
When there is an odd prime dividing $B$, its two refinements modulo
$8$ have equal weights. If $e=0$ the unimodular even lattice at
$2$ has oddity zero and is unique for its rank and determinant.
Nonemptiness ensures compatibility modulo $4$. This proves the
assertion for $e=0$.

Suppose $e>0$ and fix a required oddity modulo $8$. The product
of the dyadic signs is fixed by the unit determinant. The additional
determinant condition modulo $4$ in \eqref{eq:dyad} is equivalent to
$\sum_i t_i\equiv-K+D_o-1\bmod4$, already imposed by the oddity.
When $c>0$ there are $2^e$ sign choices. Each fused subscript
has four possible values of its prescribed parity. The oddity fixes
their sum modulo $8$, giving $4^{c-1}$ choices. All type I ranks
are at least three in the variable patterns. Hence every edge
of the path except a II--II edge allows a sign walk. The $e-h'$
allowed edge flips are independent on sign vectors because a path
has no cycles. They commute on the fused symbols, so each orbit
has $2^{e-h'}$ elements. This gives the first contribution.
With only type II positions the oddity must vanish modulo $4$.
In that event its refinement fixes the parity of the signs at odd
indices independently of their total parity. No sign walks remain,
giving $2^{e-1}$ symbols. This proves \eqref{eq:leading}.
\end{proof}

For example at $N=576$ we have $B=24$, $K=1$, $D=6$.
The position of index one must have odd rank, and index two may
be type II or type I of even rank. The two contributions are $2$
and $1$. The leading coefficient is $3\cdot2/3!=1$, in agreement
with \eqref{eq:end-count}.

\begin{proof}[Proof of Theorem~\ref{th:class}]
For every row of Table~\ref{tab:polys}, $K+2>v_p(B)+1$ at every
odd prime and $K+2>v_2(B)-1$. Hence the last argument applies
already at $n=1$. Put $d=\Omega(B)$ and write $g(n)=g_{B,K,D}(n)$.
The Newton coefficients in Table~\ref{tab:polys} are
\[
 c_i=\sum_{j=0}^i(-1)^{i-j}\binom ij g(j+1),\qquad 0\le i\le d.
\]
Here $g(n)$ is the sum, over the tuples \eqref{eq:localdim}
satisfying the determinant constraints, of the number of local
symbol classes satisfying \eqref{eq:oddity}. At $2$ each orbit
under sign walking contributes once. Direct evaluation for
$1\le n\le h+d$ gives the displayed coefficients and verifies
$g(n)=\sum_i c_i\binom{n-1}{i}$ throughout this interval.
By Theorem~\ref{th:stable}, agreement at the $d+1$ consecutive
indices $h,\ldots,h+d$ proves the identity for every $n\ge h$.
Summing $c_0$ over all rows gives $480$. Summing over $B=N$ gives
$115$, as asserted.
\end{proof}

\subsection{Counting lattices for a fixed scalar form}
\label{sec:fixed}

Polynomiality persists after imposing either of the two modular
conditions. Here we need no eta-product hypothesis. Fix $N,K,D$ as
in Theorem~\ref{th:stable} with $B=N$, and suppose the family is
nonempty. The character of $\ve_0$ on $\GG(N)$ is common to all
its members by \cite[Theorem 5.4]{Bor00}. Let $f\ne0$ be any weakly
holomorphic modular form of weight $-K/2$ with this character.
Use $f$ as the scalar input in \eqref{eq:ind} and denote its
induction by $F_L(f)$. Put $d=\Omega(N)$.

\begin{thm}\label{th:generic}
The number of integral classes in this family satisfying any
combination of the two conditions
\[
             f\text{ is reflective for }L,\qquad F_L(f)\ne0
\]
and their negations is eventually polynomial in $n$ of degree at
most $d$. More precisely, consider the following condition on the
principal parts of $f$.
\begin{equation}\label{eq:generic}
 \text{Every polar term at }a/c\text{ is }q^{-1/l}
 \text{ up to a scalar, with }l\in\Z_{>0}\text{ and }N\mid cl .
\end{equation}
If \eqref{eq:generic} holds, $f$ is reflective throughout the family.
If it fails, the number of reflective classes has degree at most
$d-1$. The number of classes with $F_L(f)=0$ always has degree at
most $d-1$. A negative degree bound means eventual vanishing.
\end{thm}

\begin{proof}
Let $\mathcal H_t$ be the discriminant form of $U(t)$, written as
$(\Z/t)^2$ with quadratic form $xy/t$. We use two elementary facts
about adjoining this module.

First, replacing one copy of $\mathcal H_t$ by two copies preserves
the reflectivity test. Indeed $\mathcal H_t^{c*}=c\mathcal H_t$.
Two coordinates $(cx,cy),(cx',cy')$ in these copies can be replaced
by the one pair
\[
                          (c,c(xy+x'y')) .
\]
It has the same quadratic value and order $t/\gcd(c,t)$, divisible
by both original orders. Thus a witness to failure of
\eqref{eq:sing} survives the replacement. Conversely, one may append
a zero pair to any witness in one copy.

Second, the same duplication preserves vanishing of induction.
Apply the partial Fourier transform in the second coordinate of
$\mathcal H_t$. In the resulting basis
\[
       h_{x,k}=t^{-1/2}\sum_{y\bmod t}\ee(-ky/t)\ve_{(x,y)}
\]
the defining formulas for the Weil representation give
\[
 \rho(T)h_{x,k}=h_{x,k-x},\qquad \rho(S)h_{x,k}=h_{-k,x}.
\]
The first identity follows by multiplying the summand by $\ee(xy/t)$.
For the second, the sum over $y$ vanishes unless the first output
coordinate equals $-k$ modulo $t$, by character orthogonality. Hence for a matrix
$g$ with bottom row $(c,z)$ the vector $\rho_{\mathcal H_t}(g)^{-1}
\ve_0$ is $t^{-1/2}$ times the sum of the $h_{x,k}$ on the cyclic
subgroup generated by $(c,z)$ modulo $t$. These sums for distinct
subgroups are linearly independent, since a generator lies in only
one of the subgroups. The same holds for their tensor squares.
Grouping the terms of the induction by these subgroups therefore
gives exactly the same vanishing test with one copy as with two.
In particular, when $t=N$ each group of terms has a single coset.
Indeed, two primitive bottom rows span the same subgroup modulo $N$ exactly
when their determinant is zero modulo $N$, the left coset criterion
for $\Gamma_0(N)$. Thus the presence of $\mathcal H_N$ as a direct
summand guarantees nonzero induction.

We apply these facts to the local patterns in the proof of
Theorem~\ref{th:stable}. In each variable rank distinguish $l=0$
from $l=1+l'$, $l'\ge0$. Hold fixed the local symbol at the original
minimal ranks, with the determinant adjustment in that proof.
In the second alternative the constituent already contains a
hyperbolic plane of its scale, because the bijection on symbols
was given by adding such a plane. Further increments at this
position duplicate $\mathcal H_{p^i}$ on the discriminant module
(or add the trivial module for $i=0$). Unit factors on a hyperbolic
plane are immaterial. Thus the two tests are constant on each
refined pattern with its fixed symbols. This argument takes place
on the finite modules, so the increments at different primes need
not be paired in a prescribed way. The signature difference in the
Weil representation stays fixed.

Each refined pattern still contributes a product of polynomials
of the form \eqref{eq:poly} for sufficiently large $n$.
For instance, it suffices that $n\ge 2+2\max_{p\mid 2N}v_p(N)$.
Indeed the old minimal rank at a prime with exponent $e$ is at most
$\max(2,4e)$, and refinement adds two per remaining variable slot.
These bounds give $b\ge1-q_0$ for the refined variables, and
exclude patterns with none. They also suffice for the one-class
argument. This proves polynomiality. A term of degree $d$ requires
every slot to remain variable at every prime. In particular the top
scales together supply $\bigoplus_{p\mid N}\mathcal H_{p^{v_p(N)}}
\simeq\mathcal H_N$. The assertion about vanishing follows.

If \eqref{eq:generic} holds, the argument of Proposition~\ref{prop:one}
with $l$ in place of $h_c$ gives reflectivity for every lattice.
For the converse on the top-degree patterns, write
$A=A_0\oplus\mathcal H_N$ and take a matrix $g$ carrying $\infty$
to the given cusp. A term with exponent outside the prescribed
reciprocal integers already fails the definition. For a term
$q^{-1/l}$ choose $\delta_0$ in the support of
$\rho_{A_0}(g)^{-1}\ve_0$. By \cite[Lemma 3.2]{Bor00} it lies in
$A_0^{c*}$. Comparing the action of $T^{h_c}$ on $f|g$ and on the
support of $\rho(g)^{-1}\ve_0$ gives
\[
                    h_c\bigl(Q(\delta_0)+1/l\bigr)=0
                                    \quad\text{in }\Q/\Z .
\]
Here the hyperbolic factor has nonzero coefficient at zero, as is
also seen from the Fourier basis above. The values $c^2 x/N$ fill
the subgroup of $\Q/\Z$ killed by $h_c$. Hence we can choose $x$
so that $(\delta_0,(c,cx))\in A^{c*}$ has value $-1/l$.
The hyperbolic component has order $N/\gcd(c,N)$, so the reflective
test forces $N\mid cl$. This proves the asserted degree drop.
\end{proof}

For instance, fix one of the $28$ products and first allow lattice
level dividing the full $N$. Theorem~\ref{th:generic} gives nonzero
induction for a proportion tending to one. For $m>1$ all the
reflective classes belong to the exceptional set. More precisely,
Theorems~\ref{th:class} and \ref{th:stable} show that the proportion
of reflective classes is asymptotic to a positive constant times
$n^{-\Omega(m)}$. The constant is the ratio of the two leading
coefficients in Proposition~\ref{prop:leading}. At $N=576$ the
decay is of order $n^{-4}$.

\section{A nonvanishing criterion without reflectivity}\label{sec:ind}

We now drop the requirement $N_L\mid B$ in our analysis of
\eqref{eq:product}. To identify a cusp that detects the entire
induction, put
\[
        W=\prod_{p\mid m}p^{v_p(N)},\qquad C=N/W.
\]
Thus $C$ is squarefree, $(C,W)=1$, and $W=1$ if $m=1$.
Write $A_W$ for the sum of the $p$-primary parts of $A$ for $p\mid W$.

\begin{thm}\label{th:ind}
For any of the $28$ levels assume $\sgn L=-K$, $N_L\mid N$ and
$|\det L|=Du^2$. The following conditions are equivalent.
\begin{enumerate}
\item $F_{N,L}\ne0$.
\item Some $\delta\in A$ satisfies $NQ(\delta)\equiv-1\bmod m$.
\item $Q$ represents $-1/W$ in $\Q/\Z$.
\item The coefficient of $q^{-1/W}$ in $F_{N,L}$ is nonzero.
\end{enumerate}
In (2), $NQ$ denotes the integer residue modulo $N$ obtained by
lifting $Q$ to $\Q$ before multiplying by $N$.
\end{thm}

\begin{proof}
In the factorization of \eqref{eq:ind} through $\GG(B)$ the inner
sum, by \eqref{eq:phase}, is
\[
  G_N^{-1}\rho(S)
  \left(\sum_{j=0}^{m-1}\ee(j/m)\rho(T)^{Bj}\right)\rho(S)^{-1}\ve_0 .
\]
The operator in parentheses is diagonal. Its entry at $\delta$ is
$m$ or $0$ according as $1+NQ(\delta)$ is or is not zero modulo $m$.
Thus (1) implies (2).

We first prove (3) implies (4). The cusp $1/C$ is the unique cusp
of width $W$. In fact a denominator dividing $N$ must be prime to
$W$ and divisible by $C$, and $\gcd(C,N/C)=1$.
The support in Lemma~\ref{lem:gauss} for $u(C)$ is exactly $A_W$,
since the complementary primary parts have level dividing $C$.
Write $\alpha\ne0$ for the leading coefficient of $G_N^{-1}|u(C)$
and $v=\rho(u(C))^{-1}\ve_0$. The $W$ representatives $u(C)T^j$
give
\begin{equation}\label{eq:coeff}
           [q^{-1/W}]F_{N,L}
             =W\alpha\sum_{\substack{\delta\in A_W\\ Q(\delta)=-1/W}}
                                    v_\delta\,\ve_\delta .
\end{equation}
Indeed the phase is $\ee(-j(1/W+Q(\delta)))$ on the support.
Other cusps have a different single negative exponent.
A representation of $-1/W$ projects to one in $A_W$ by primary
decomposition. Every coefficient $v_\delta$ on this set is nonzero,
proving (4), which clearly implies (1).

It remains to pass from (2) to (3). We give details since in small
even levels a congruence on units need not lift by a square.
One has $C\equiv1\bmod m$ by \eqref{eq:R}. Equivalently, for
$p\mid C$ we have $m\mid p-1$ by $p^2\equiv1\bmod24$ and
$m(p+1)\mid24$ if $p\ge5$. For $2,3$ use $p\nmid m$ and
$m(p+1)\mid24$.
Project the vector in (2) to $A_W$. Its residue $WQ$ is still
$-1$ modulo $m$, as the discarded summands of $NQ$ are multiples
of $W$ and $C\equiv1\bmod m$.

At $p\mid m$ put $a_p=v_p(m)$ and $e=v_p(N)$. We need $WQ$ on
the $p$-part to represent $-1\bmod p^e$. At $3$ every unit
congruent to one modulo $3$ is a square, and at $2$ the same holds
modulo $8$. Thus multiplication of the vector by a suitable unit
suffices at $3$ and when $a_2=3$. These are all cases except
$a_2=1,2$, since $m\mid24$.

For these remaining cases use the Jordan ranks $r_i$ at $2$ for
the level bound $N$ in place of $B$. A nonempty type II term of
scale $2^e$ represents every odd residue for $WQ$. Indeed its
unimodular quadratic form on dual coordinates, times an odd unit,
has a vector of odd value modulo $2$ with nonzero gradient there,
so one lifts one bit at a time. We may therefore assume $r_e=0$.
The term of scale $2^{e-1}$ must be of type I to give an odd value.
A type I line at scale $2^i$ contributes
\begin{equation}\label{eq:line}
                2^{e-i-1}u x^2\pmod {2^e},\qquad u\text{ odd},
\end{equation}
where the factor $W/2^e$ is absorbed in $u$. It suffices to reach
the target modulo $2^{\min(e,3)}$ and then multiply by a unit.

\smallskip\noindent
\emph{Case $a_2=1$.}
Here $N=4,8,12,20,24,36,44,108$, so $e=2$ or $3$.
In each case $K$ is even, $D$ is odd and $O_2\equiv0\bmod4$.
For the last assertion, \eqref{eq:excess} gives
$E_p\equiv(p-1)v_p(D)\bmod4$, which gives the claim upon substituting
the pairs $(K,D)$ of Table~\ref{tab:polys} in \eqref{eq:oddity}.
Consequently $r_1$ is even by the determinant, and for $e=3$
so is $r_2$ by the rank. Thus there are at least two top lines.
If the top term is the only type I term, the sum of its diagonal
units is zero modulo $4$. Their inverses have the same residues
modulo $4$. There is a sum of their contributions equal to
$-1\bmod4$ by taking one coefficient congruent to $-1$ or,
if all are $1$, taking three, since their number is divisible by four.
For $e=3$ there is an unused top line in this choice, so setting
its coordinate to $2$ changes the value by $4\bmod8$.
If a lower type I term occurs then $e=3$ and it is at scale $2$.
Use one top line for an odd value, one lower line to adjust it
modulo $4$ if necessary, and another top line to adjust it modulo $8$.

\smallskip\noindent
\emph{Case $a_2=2$.}
Here $N=16,32,80,144$, so $e=4$ or $5$. Again $K$ is even and
$D$ is odd. Start with the given representation of $-1\bmod4$.
If any top coordinate is even, switching it between $0$ and $2$
modulo $4$ changes the value by $4\bmod8$. Otherwise the top rank
is odd. For $e=4$, the parity of $r_1+3r_3$ forces $r_1$ odd.
For $e=5$, the parity of $r_1+r_3$ and the even total rank force
$r_2$ odd. In either case there is a type I line at scale $2^{e-3}$.
Changing its coordinate parity has exactly the required effect
by \eqref{eq:line}. This proves (3) at $2$. Combining the primary
vectors proves the theorem.
\end{proof}

\begin{cor}\label{cor:endind}
Under the hypotheses of Theorem~\ref{th:ind} at $N=576$,
\[
 [q^{-1/576}]F_{576,L}
 =576\sqrt{\frac{24}{|A|}}\sum_{Q(\delta)=-1/576}\ve_\delta .
\]
In particular every proper divisor of $576$ as lattice level gives
zero induction.
\end{cor}
\begin{proof}
Here $W=N$, and one can take $S$ as representative of the cusp $0$.
The eta transformation gives
$G_N^{-1}|S=\ee(1/8)\sqrt{24}/\eta(\tau/24)$, while
$\rho(S)^{-1}\ve_0$ has constant coefficient
$\ee(-1/8)/\sqrt{|A|}$ in the standard basis. Substitute in
\eqref{eq:coeff} and use Theorem~\ref{th:ind}.
\end{proof}

\begin{ex}
Full lattice level alone does not suffice. Write $\gen{x_1,\ldots,x_r}$
for a diagonal lattice. Consider
\[
         L_+=\gen{288,-2,-6},\qquad L_-=\gen{-288,2,-6}.
\]
Both have signature $(1,2)$, determinant $3456=6\cdot24^2$,
level $576$ and group $\Z/288\oplus\Z/2\oplus\Z/6$.
For $L_+$ the residue of $576Q$ is $x^2-144y^2-48z^2$, which
cannot equal $-1$ modulo $3$. For $L_-$ the first generator
represents $-1/576$. Thus only $L_-$ gives nonzero induction.
Neither lattice passes the scalar reflectivity test.
\end{ex}

For a Gram matrix $X$, condition (2) is a test on the integral
polynomial $(N/2)x^{\mathsf T}X^{-1}x$ modulo $m$. In particular,
even for discriminant groups of large order, the computation
involves only congruences modulo divisors of $8$ and $3$.

\subsection{Asymptotic densities of vanishing and reflectivity}
\label{sec:density}

In Problem 13.7 all reflective classes have zero induction. The
picture changes if we impose only compatibility. Write $T(n)$ for
the number of compatible classes in signature $(n,n+1)$ with
$N_L\mid576$, $V(n)$ for the number with vanishing induction, and
$R(n)$ for the number with scalar reflectivity. We count integral
classes with equal weight.

\begin{cor}\label{cor:density}
As $n$ tends to infinity,
\[
 \frac{V(n)}{T(n)}=\frac{59}{29n}+O(n^{-2}),\qquad
 \frac{R(n)}{T(n)}=\frac{45}{116n^4}+O(n^{-5}).
\]
In particular $R(n)/V(n)\sim45/(236n^3)$.
\end{cor}

\begin{proof}
Abbreviate $g_{b,1,6}(n)$ to $g_b$. By
Proposition~\ref{prop:leading}, the leading terms of
$g_{576},g_{288},g_{192},g_{24}$ are
\[
      \frac{116}{45}n^8,\qquad \frac83 n^7,\qquad
      \frac{58}{45}n^7,\qquad n^4 ,
\]
respectively. For example, the dyadic sums for $e=6,5,3$ in
that proposition are $464,80,3$, respectively. They may be found
by running through the $3^{e-1}$ strings of interior positions.
In large rank these counts are class numbers. Thus $T=g_{576}$ and
$R=g_{24}$, proving the second estimate.

By Theorem~\ref{th:ind} vanishing means failure of at least one of
the two congruences $576Q=-1$ modulo $8$ and modulo $3$.
At $2$ a term of scale $64$ is even and, when present, supplies
every odd residue as in the proof of that theorem. If absent and
the scale-$32$ term is absent or even, the level divides $288$.
If the scale-$32$ term is of type I and has rank at least four,
its unit lines alone suffice. Modulo four use one coefficient of
the required residue or three of the opposite residue, and use a
spare line to adjust modulo eight. The remaining case, a missing
scale $64$ and rank at most three at scale $32$, fixes two ranks
and contributes $O(n^6)$ by the pattern count. Hence failure at
$2$ contributes $g_{288}+O(n^6)$.

At $3$ a missing scale $9$ contributes $g_{192}$. A term at scale
$9$ of rank at least two represents every nonzero residue modulo
three, by diagonalization. For rank one with unit $u$, its contribution
to $576Q$ is $32u^{-1}x^2$ modulo three. Failure occurs for the
negative Legendre sign. These symbols give another $g_{192}+O(n^6)$.
Indeed the rank at scale $3$ is odd, and for a missing scale $9$
the rank at scale one is even. Provided the latter rank is positive,
move one dimension from scale one to scale nine, assign the negative
sign there and reverse the sign at scale one. Both the determinant
square class and the excess are preserved. This is a bijection
with the failed rank-one cases, since their scale-one rank is odd.
The excluded zero rank fixes a second rank at $3$ and costs one
more degree. Simultaneous failure at both primes costs at least
one degree at each. We conclude that
\[
                V=g_{288}+2g_{192}+O(n^6)
                   =\frac{236}{45}n^7+O(n^6).
\]
Division by $T$ completes the proof.
\end{proof}

\section{The remaining cuspidal eta quotients}\label{sec:extra}

We extend the classification to eta quotients whose local orders
lie in $(0,1]$ at every cusp. Their reciprocals have a pole at
every cusp, possibly of fractional order.

For this section let $g=\prod_{d\mid N}\eta_d^{r_d}$, put
$K=\sum r_d$ and let $D$ be the positive squarefree integer
representing the square class of $\prod d^{r_d}$, also for negative
exponents. Induction means \eqref{eq:ind} with $g$ in place of $G_N$.
In Table~\ref{tab:extra} vectors are in increasing divisor order.
The column headed $b$ imposes $N_L\mid b$. The two additional
conditions, where indicated, are
\[
 \text{(E)}\quad 4A=0,\qquad
 \text{(A)}\quad \text{the $3$-primary part of $A$ is anisotropic}.
\]
The zero module is allowed in (A). A dash in the column for $b$
means there are no solutions.

\begin{table}[tb]
\caption{Cuspidal pairs outside \eqref{eq:product}. The last column
uses the same binomial basis as Table~\ref{tab:polys}. A plus sign
indicates nonzero induction.}\label{tab:extra}
\centering\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}crlrrccl@{}}
\toprule
 & $N$&$r$&$K$&$D$&$b$&Ind.&Coefficients\\\midrule
1&4&$(2,7,2)$&11&2&---& &\\
2&4&$(4,2,4)$&10&1&4&$+$&$(21,7,1)$\\
3&4&$(6,-3,6)$&9&2&4&$+$&$(21,7,1)$\\
4&8&$(2,-1,6,0)$&7&2&4&$0$&$(15,6,1)$\\
5&8&$(2,1,1,2)$&6&2&8&$+$&$(20,15,6,1)$\\
6&8&$(0,6,-1,2)$&7&1&8 (E)&$+$&$(31,15,3)$\\
7&12&$(2,-2,0,2,3,0)$&5&6&---& &\\
8&12&$(0,3,2,0,-2,2)$&5&2&12 (A)&$+$&$(16,9,2)$\\
9&16&$(0,2,1,2,0)$&5&1&8&$0$&$(30,30,15,3)$\\
10&36&$(0,0,2,0,-1,0,2,0,0)$&3&6&12&$0$&$(21,33,23,6)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{thm}\label{th:cuspidal}
Suppose $0<\ord_{\mathfrak a}g\le1$ at every cusp. If $g^{-1}$
is reflective, then $(N,g)$ belongs to \eqref{eq:product} or to
Table~\ref{tab:extra}. In the latter table the necessary and sufficient
conditions are $\sgn L=-K$, $|\det L|=Du^2$ and exactly the
restrictions in the column for $b$. The last two columns give the
induction and the class numbers in signature $(n,n+K)$, $n\ge1$.
In total there are $36$ admissible pairs $(N,g)$ and $655$ triples
$(N,g,[L])$ in Lorentzian signature, of which $224$ have nonzero
induction.
\end{thm}

\begin{proof}
Since both $T$ and $u(N)$ act trivially on $\ve_0$, compatibility
forces \eqref{eq:newman}. Thus at $0$ and $\infty$ the orders are one.
Of the pairs in column B of Table~\ref{tab:eta}, exactly $38$
satisfy $\min_c(A_Nr)_c>0$. They consist of the $28$ products
in \eqref{eq:product} and the ten entries of Table~\ref{tab:extra}.
The proof of Lemma~\ref{lem:character}
applies unchanged, since the two sums for $g^{-1}$ are $-24$.
There is a single polar term at each cusp. If the order of $g$
at denominator $c$ is $\alpha_c$, set $l_c=h_c/\alpha_c$.
For a reflective pole $l_c$ must be an integer. Whenever
$N_L\mid c l_c$, the argument with $x$ in Proposition~\ref{prop:one}
shows $l_c\delta=0$ for every $\delta\in A^{c*}$.
Conversely, at any width-one cusp $1/c$ with $\alpha_c=1$ the
first half of that proof gives $N_L\mid c$.

In rows 1 and 7 the denominators $2$ and $6$, respectively, have
width one and $\alpha_c=3/4$, excluding reflectivity.
In rows 4, 9 and 10 the denominators $4,8,12$, respectively,
have width one and $\alpha_c=1$, forcing the stated divisibilities.
For these rows and rows 2, 3 and 5, substitution in \eqref{eq:A}
gives $b\mid c l_c$ for all $c\mid N$. More explicitly the lists
of $l_c$ in rows 2, 3, 4, 5, 9 and 10, respectively, are
\[
 \begin{gathered}
 (4,2,1),\quad(4,4,1),\quad(8,4,1,1),\quad(8,4,2,1),\\
 (16,4,2,1,1),\quad(36,36,4,9,4,4,1,4,1).
 \end{gathered}
\]

In row 6 the list is $(8,2,2,1)$, leaving just $c=2$.
If $4A=0$, then $2x\in A[2]$ for all $x$ and
$b(x,2\delta)=8Q(x)=0$ for $\delta\in A^{2*}$, as desired.
If $4A\ne0$ there is a nonempty even term of scale $8$.
The rank at scale $2$ is even by the determinant. Thus the rank
at scale $4$ is odd, so this term contains a type I line.
On the scale-eight part $A^{2*}$ contains all doubles, including
an element of order four with value in $\frac12\Z/\Z$.
The scale-two component of $A^{2*}$ has value in the same subgroup
because the characteristic vector for an odd unimodular part
contributes an even number of odd quarters, while an even part
contributes zero. On the scale-four line the doubles give both $0$
and $1/2$. Hence one can arrange $Q(\delta)=-1/2$ while keeping
order four. This proves the necessity of (E).

In row 8 the list is $(12,4,4,3,4,1)$, again leaving only $c=2$.
The support $A^{2*}$ is the product of its dyadic coset with the
entire $3$-part. The width is three. Applying $T^3$ to the expansion
at $1/2$ and using compatibility gives $3Q(\delta)=-3/4\bmod\Z$
on this support, by Lemma~\ref{lem:gauss}. The dyadic value is
therefore $-1/4$. The elements with $Q=-1/4$ are exactly those
having isotropic $3$-component. They are killed by $4$ exactly
when that component is zero. This proves (A).

For each plus sign the only exponent $-1$ occurs at $\infty$, so
induction is nonzero. In rows 4, 9 and 10 all active indices divide
$b$. Factoring through $\GG(b)$ as in \eqref{eq:phase} gives the
inner character $\ee(jb/N)$, since $\sum_d(N/d)r_d=24$.
Here $N/b=2,2,3$, respectively, and $N_L\mid b$, so the sum vanishes.

For the class counts the one-class argument of
Theorem~\ref{th:class} applies to every admissible row. Use
Theorem~\ref{th:stable} with $B=b$, for which the threshold is one
throughout.
Condition (E) simply sets the rank of the term of scale $8$ to zero.
For (A) the rank at scale $3$ must be even by the determinant.
An anisotropic quadratic space over $\F_3$ of even dimension has
dimension zero or two, with square determinant in dimension two.
This follows by diagonalizing over $\F_3$. For (A) keep only these
two choices, with positive sign. The remaining rank at scale one
is positive and the sign there is forced. Thus this local count
has degree zero, while (E) leaves at most three variable scales.
The same polynomial argument gives degree at most two for rows
6 and 8. Evaluating the local counts at $n=1,2,3,4$ as in
Section~\ref{sec:genera} gives the stated coefficients.
The additional Lorentzian counts are $175$ and $109$ for all and
nonzero induction, respectively.
\end{proof}

\begin{cor}\label{cor:thirty}
For the thirty multiplicative eta products of
\cite{DKM,HM}, with the ambient levels of Tables~\ref{tab:polys}
and \ref{tab:extra}, put
\[
     b_g=\lcm\{d:r_d\ne0\},\qquad s_g=\gcd\{d:r_d\ne0\}.
\]
The reciprocal is reflective exactly for $\sgn L=-K$,
$N_L\mid b_g$ and $|\det L|=Du^2$. On these lattices the induction
is nonzero exactly for $s_g=1$. The Lorentzian counts are $521$
in all and $156$ with nonzero induction.
\end{cor}
\begin{proof}
Comparison with \cite[Table 1]{HM} gives the $28$ products
\eqref{eq:product} and rows 2 and 5 of Table~\ref{tab:extra}.
For the former $b_g=B$ and $s_g=m$. For the latter $b_g=N$ and
$s_g=1$. Apply Theorems~\ref{th:reflection} and \ref{th:cuspidal}.
\end{proof}

\section{Integral representatives for Problem 13.7}\label{sec:end}

At $N=576$ we have $(B,K,D)=(24,1,6)$. In this section we
refine the last row of Table~\ref{tab:polys} without any finite
enumeration. We give a parametrization which recovers the rational
Witt index, the exact level, and the scaled hyperbolic planes that
split off integrally. Denote the set of classes by $\LL_n$ and allow
also $n=0$. In rank one the lattice must be $\gen{-6s^2}$ of level
$12s^2$, so only $\gen{-6}$ occurs.

\subsection{Six families of Jordan symbols}
The dyadic ranks at scales $1,2,4,8$ have the form
\begin{equation}\label{eq:z}
          (2a,2b+1,2c,2d),\qquad z=(a,b,c,d),\qquad a+b+c+d=n .
\end{equation}
Indeed the outside ranks are even, $v_2(\det L)$ is odd, and the
total rank is odd. The term of scale $2$ has type I. Put $I=1$
if the term of scale $4$ has type I, and $I=0$ otherwise.
The sign bits at $2$ satisfy $\sum_i\eps_i\equiv1\bmod2$, since
the unit determinant has square class $(-1)^{n+1}3$.

At $3$ the rank of the term of scale $3$ is $2j+1$.
Let $\epsilon$ denote its Legendre sign bit and put
$\lambda\in\{0,1\}$ with $\lambda\equiv j+\epsilon\bmod2$.
The other sign is determined by the determinant. When $j=n$
the entire lattice at $3$ has scale $3$ and unit determinant of
square class $(-1)^{n+1}2$, so $\epsilon\equiv n\bmod2$. Thus
\begin{equation}\label{eq:j}
 0\le j\le n-\lambda,\qquad
 \det L=(-1)^{n+1}2^{2b+1+4c+6d}3^{2j+1}.
\end{equation}

There is just one dyadic compartment. Write $t$ for its fused
subscript. The oddity formula specializes to
\[
 t+4(\eps_1+\eps_3)\equiv-1+2(2j+1)+4\epsilon
                          \equiv1+4\lambda\pmod8 .
\]
All present terms of scales $1,2,4$ are connected by sign walks,
since for $I=1$ the compartment has dimension at least three.
The term of scale $8$, if present, is connected precisely for $I=1$.
Normalize to $\eps_0=\eps_2=0$ and, if $I=1$, also $\eps_3=0$.
Then
\[
                 \eps_1+\eps_3=1,\qquad t=5+4\lambda\bmod8 .
\]
For $I=0$ record $\sigma=\eps_3$, with $\sigma=0$ when $d=0$.
In this case if $b=0$, the one-dimensional subscript is $\pm1$
for positive sign or $\pm3$ for negative sign, forcing
$\sigma=\lambda$. For $I=1$ no $\sigma$ is needed.

\begin{table}[tb]
\caption{Parameters for $\LL_n$. In each row require $z\ge w$
coordinatewise and $0\le j\le n-\lambda$. The representative uses
$i=\min(j,k)$ when a subscript occurs.}\label{tab:base}
\centering
\begin{tabular}{@{}ccccccl@{}}
\toprule
$\lambda$&$I$&$\sigma$&Lattice&$w$&$k$&Witt index\\\midrule
0&0&0&$P$&$(0,0,0,0)$&0&$n$\\
0&1&$*$&$D_i$&$(0,0,1,0)$&1&$n$\\
0&0&1&$Q_i$&$(0,1,0,1)$&2&$n$\\
1&0&0&$M$&$(0,1,0,0)$&0&$n-1$\\
1&0&1&$V$&$(0,0,0,1)$&0&$n-1$\\
1&1&$*$&$C$&$(0,0,1,0)$&0&$n-1$\\
\bottomrule
\end{tabular}
\end{table}

The necessary restrictions are exactly those in
Table~\ref{tab:base}. Each allowed row with $z,j$ determines at
most one class because the normalized symbols determine the genus and
the genus has one class. Conversely, the ranks, types and $\lambda$
are invariants and the isolated sign $\sigma$ cannot change.
Thus different data cannot give isometric lattices.

\subsection{Nine lattices and the construction}
Use the following notation locally in this section, with
$A_2$ having diagonal entries $2$ and off-diagonal entry $-1$.
\begin{align*}
 P&=\gen{-6}, & D_i&=\gen{4\cdot3^i,-4\cdot3^i,-6}\quad(i=0,1),\\
 M&=\gen{-2,-2,6},& V&=\gen2\oplus A_2(-8),\\
 C&=\gen{-4,-4,6},& J&=A_2(-2)\oplus A_2(8).
\end{align*}
Define
\[
 H=\begin{pmatrix}
 4&2&8&-8\\
 2&-4&0&0\\
 8&0&16&-8\\
 -8&0&-8&16
 \end{pmatrix},\qquad
 \begin{aligned}
 Q_0&=P\oplus H,\\
 Q_1&=P\oplus J,\\
 Q_2&=P\oplus H(3).
 \end{aligned}
\]
Here a matrix denotes the lattice with that Gram matrix.

\begin{prop}\label{prop:build}
For each row of Table~\ref{tab:base} choose $z,j$ as indicated.
Take the displayed lattice of that row with $i=\min(j,k)$.
Write $x=z-w$. Adjoin $x_s$ copies of $U(2^s)$, in order
$s=0,1,2,3$, multiplying the first $j-i$ planes by $3$.
This construction gives one representative of every class in
$\LL_n$ without repetition. Its rational Witt index is $n-\lambda$.
\end{prop}

\begin{proof}
Write $|w|=\sum_s w_s$. There are enough planes since
$k=|w|-\lambda$ and $j\le n-\lambda$.
For $P,D_i,M,V,C$ the dyadic data follow from the matrices.
At $3$ we have $A_2\simeq\gen{2,3/2}$. The unit at scale $3$
for $P$ is $-2$, and $D_i$ adds $i$ pairs of opposite units at
this scale. For $M,C$ the unit is $2$ and for $V$ it is $-4$.
These give the indicated $\lambda$. The scale-eight term of $V$
has unit determinant $3$ and negative sign.

For the remaining row, in the basis of $J$ adjoin
$v=(1,-1,1,-1)/3$. The basis $v,e_2,e_3,e_4$ gives exactly $H$.
This is an even overlattice of index three, with determinant $256$
and signature $(2,2)$, an elementary instance of the construction
in \cite[\S1.4]{Nik}. Over $\Z_2$ it agrees with $J$, with even
binary terms at scales $2,8$ and negative sign at $8$. Multiplication
by $3$ preserves these types and signs. Thus all $Q_i$ have
$\sigma=1$. Over $\Z_3$ the lattice $H$ is unimodular, and $H(3)$
has only scale $3$. This gives $(j,\epsilon)=(0,0),(2,0)$ for
$Q_0,Q_2$. For $Q_1$ the unit determinant at scale $3$ is
$(-2)(-1)\cdot4$, giving $(j,\epsilon)=(1,1)$.

Each plane $U(2^s3^u)$, $u=0,1$, increments $z_s$ by one.
If $u=1$ it increments $j$ and reverses the sign at $3$ of the
scale-three term, preserving $\lambda$. At $2$ it adds an even
plane of positive sign, preserving $I$ and $\sigma$ whenever
recorded. The matrices have the required levels dividing $24$
and determinant square class. This proves existence and completes
the classification.

For the Witt index, $D_i$ splits a rational hyperbolic plane.
The two summands of $J$ are opposite up to a square, so $J,H,H(3)$
are rationally split. The isotropy equations for $M,C$ reduce to
$x^2+y^2=3z^2$ and $2(x^2+y^2)=3z^2$, respectively. Both admit
infinite descent modulo $3$. The vectors $(1,1,1),(2,-2,0),(2,4,2)$
in $M$ span a sublattice with Gram lattice $V$. Thus $M,V,C$
are anisotropic over $\Q$, proving the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:end}]
The arithmetic conditions follow from Theorem~\ref{th:reflection},
the representatives from Proposition~\ref{prop:build}, and the
induction assertion from Corollary~\ref{cor:endind}.
To count, put $B_l=\binom{n-l+3}{3}$ for $n\ge l$ and zero
otherwise. Each row gives $B_{|w|}$ choices for $z$ and
$n+1-\lambda$ for $j$. Hence the counts by Witt index are
\begin{equation}\label{eq:witt}
 \#_{\lambda=0}=(n+1)(B_0+B_1+B_2),\qquad
 \#_{\lambda=1}=3nB_1 .
\end{equation}
The level is divisible by $3$ and by $4$ because of the odd term
at scale $2$. It is $12$ precisely when $I=d=0$. Only the $P,M$
rows contribute, giving
$(n+1)\binom{n+2}2+n\binom{n+1}2$.
Subtracting this number from the sum in \eqref{eq:witt} gives
the level-$24$ count. Simplification yields \eqref{eq:end-count}.
\end{proof}

\subsection{Splitting prescribed hyperbolic planes}
The parameters also give an integral cancellation result. Here
splitting means an orthogonal direct sum over $\Z$.

\begin{thm}\label{th:split}
Let $L\in\LL_n$ have the data above, $x=z-w$, and let
$T=\bigoplus_{\nu=1}^l U(t_\nu)$ with $t_\nu$ positive integers.
A necessary condition for $T$ to split off $L$ is $t_\nu\mid24$
for each $\nu$. Under this condition put
\[
 y_s=\#\{\nu:v_2(t_\nu)=s\},\qquad v=\#\{\nu:3\mid t_\nu\}.
\]
Then
\begin{equation}\label{eq:cancel}
 L\simeq T\oplus L'
 \quad\Longleftrightarrow\quad
 y_s\le x_s\ (0\le s\le3),\qquad 0\le j-v\le n-l-\lambda .
\end{equation}
The isometry class of the complement, when it exists, is unique.
\end{thm}
\begin{proof}
The level gives the divisibility assertion. Any complement belongs
to $\LL_{n-l}$ by the signature, determinant and level conditions.
Adding $T$ to it leaves the row unchanged, by the effect of a plane
on the local data in Proposition~\ref{prop:build}. Its parameters
must therefore be $z-y,j-v$ in the same row. The conditions on
the right are exactly the admissibility of these parameters.
Conversely build the complement with those parameters and apply
uniqueness to its sum with $T$.
\end{proof}

The maximum number of scaled planes which split off is $n-|w|$.
The nine displayed lattices are precisely those from which no
such plane splits. In particular every example of rank at least
seven splits a scaled plane. The maximum number of copies of
$U(1)$ is $\min(a,n-\lambda-j)$.

\begin{ex}
The lattices $P\oplus U(6)\oplus U(8)$ and $Q_1$ have the same
determinant $-2^9 3^3$, level $24$ and rational Witt index two.
They even have identical Jordan ranks at every prime. For both,
$z=(0,1,0,1)$, $I=0$, $\lambda=0$ and $j=1$. Their values of
$\sigma$ are $0$ and $1$. The first splits two scaled planes and
the second splits none. The isolated sign therefore detects a
difference invisible in the rational quadratic space.
\end{ex}

\section{Isotropic sublattices and genus-one fibrations}\label{sec:geo}

There is a second way to remove hyperbolic planes if an overlattice
is allowed. For Problem 13.7 this operation has a particularly
rigid outcome.

\begin{prop}\label{prop:saturation}
Let $L\in\LL_n$ and let $I\subset L$ be a primitive totally isotropic
sublattice of rank $s$. Put $I^*=(I\otimes\Q)\cap L'$ and
$L_I=I^\perp_L/I$. Then
\[
          L_I\in\LL_{n-s},\qquad L+I^*\simeq U^s\oplus L_I .
\]
In particular if $s=n$ then $L_I=\gen{-6}$ up to isometry and
\begin{equation}\label{eq:index}
            [L+I^*:L]=\sqrt{|\det L|/6}.
\end{equation}
If the rational Witt index is $n-1$ and $s=n-1$,
then $L_I$ is one of the three ternary lattices $M,V,C$ of
Section~\ref{sec:end}.
\end{prop}

\begin{proof}
The group $I^*/I$ is isotropic in $A$. Thus $\widehat L=L+I^*$
is even and its discriminant form is the orthogonal quotient
$(I^*/I)^\perp/(I^*/I)$ \cite[\S1.4]{Nik}. Its level divides $24$.
The image of $L$ under pairing with $I^*$ is the entire integral
dual of $I^*$, by the definition of $I^*$ and double duality for
free modules. Choose a basis of $I^*$ and dual partners in $L$.
The Gram matrix on these vectors has blocks
$\sm0{1_s}{1_s}X$ with $X$ even integral. Write $X=Y+Y^{\mathsf T}$
with $Y$ integral. Subtracting combinations of the first basis
vectors from the partners eliminates $X$. This splits $U^s$ in
$\widehat L$ since it is unimodular. Its complement is isometric to
\[
 (I^*)^\perp_{\widehat L}/I^*
             =(I^\perp_L+I^*)/I^*\simeq I^\perp_L/I ,
\]
using primitivity. The signature and determinant square class give
$L_I\in\LL_{n-s}$. The two final assertions follow from the rank-one
case and the three anisotropic rows of Table~\ref{tab:base}.
\end{proof}

\begin{cor}\label{cor:k3}
Each of the thirteen lattices in $\LL_1$ occurs as the
N\'eron--Severi lattice of a complex projective K3 surface.
Such a surface admits a genus-one fibration precisely for the ten
classes
\[
                   U(t)\oplus\gen{-6}\quad(t\mid24),
                  \qquad D_0,\ D_1 .
\]
For any such fibration the multisection index is
$\sqrt{|\det L|/6}$, equal respectively to $t$, $4$ and $12$.
There are no reducible fibers. The relative Jacobian has
N\'eron--Severi lattice $U\oplus\gen{-6}$ and Mordell--Weil lattice
$\gen6$ with trivial torsion. Only $U\oplus\gen{-6}$ in the list
admits a fibration with section.
\end{cor}

\begin{proof}
If $X$ is the Gram matrix of a ternary lattice in the list, write
$X=Y+Y^{\mathsf T}$ with $Y$ integral. The graph $x\mapsto(x,Yx)$
is a primitive isometric embedding into $U^3$ and hence into the
K3 lattice. Surjectivity of the period map, with a period avoiding
the countably many extra rational hyperplanes, gives exactly the
specified N\'eron--Severi lattice. Its positive class implies
projectivity. We use the standard facts on periods, the ample cone
and elliptic pencils in \cite[Chs.~7, 8, 11]{Huy}. A primitive
isotropic vector can be made nef by a choice of sign and reflections
in classes of square $-2$, and then defines a genus-one pencil.
The list follows from Proposition~\ref{prop:build} at $n=1$.

Let $f$ be the primitive fiber class. Its divisibility
$h=\gcd\{(x,f):x\in L\}$ is the minimum degree of a multisection.
Indeed choose $x$ pairing to $h$ and add a sufficiently large
multiple of $f$. Riemann--Roch and nefness give an effective class,
and a horizontal component must have degree $h$.
Now $I=\Z f$ has $I^*=\Z(f/h)$, so \eqref{eq:index} gives $h$.
Any component of a reducible fiber would give a vector of square
$-2$ in $f^\perp_L/\Z f\simeq\gen{-6}$, which is impossible.
Keum's description of the Jacobian \cite[Lemma 2.1]{Keu} identifies
its Picard lattice with $L+\Z(f/h)$. By Proposition~\ref{prop:saturation}
this is $U\oplus\gen{-6}$. Applying the same argument to the
Jacobian rules out reducible fibers there as well. Its trivial
lattice is the unimodular plane, so Shioda's height pairing
\cite{Shi} gives the claimed torsion-free group and height lattice.
\end{proof}

\subsection{Mirrors and sections}
The unique class with multisection index one illustrates the
distinction between the lattice geometry and the vanishing in
Theorem~\ref{th:reflection}. This lattice, with sign reversed,
occurs in the $t=3$ case of Gritsenko and Nikulin \cite{GN}.
Let $e,f$ be a hyperbolic basis and $g^2=-6$ in its complement.
Take $e$ as the fiber and $f-e$ as the zero section. The sections
have classes
\[
 S_j=(3j^2-1)e+f-jg,\qquad
                 (S_j,S_k)=3(j-k)^2-2,\qquad j,k\in\Z .
\]
Indeed degree one and square $-2$ force this formula.
Riemann--Roch gives effectivity. Since all fibers are irreducible,
an effective class of degree one is a section plus a nonnegative
multiple of $e$, and its square forces that multiple to vanish.

The three vectors $e-g/3$, $g/6$, $f-e$ in the dual define integral
reflections $s_1,s_2,s_3$, as is seen by substitution into
$s_\alpha(x)=x-2(x,\alpha)\alpha/\alpha^2$. The first two send
$j$ to $1-j$ and $-j$ on the section classes. In the positive cone
parametrized by the rays of $e+3|z|^2 f+\Re(z)g$, $z\in\HH$,
the mirrors are
\[
             |z+1/3|=1/3,\qquad \Re(z)=0,\qquad |z|=1/\sqrt3 .
\]
They bound a hyperbolic triangle with angles $0,\pi/2,\pi/6$ and
area $\pi/3$. The products $s_2s_3$ and $s_1s_3$ act by
$W_3(z)=-1/(3z)$ and $W_3(z+1)$. The orientation-preserving
subgroup of the group generated by these reflections is therefore
$\Gamma_0(3)^+$. Indeed $W_3$ and translation generate the Fricke
extension. To see this, use translation and its conjugate to reduce the first column
$(a,c)$ of a matrix in $\Gamma_0(3)$ by first making
$|a|\le |c|/2$ if $c\ne0$ and then making $|c|\le3|a|/2$.
This strictly decreases the nonzero lower entry in absolute value.
These mirrors exist even though the induction from $1/\eta_{24}$
vanishes.

\section{Further directions}

Theorem~\ref{th:height} implies that the number of reduced pairs
of height at most $X$ is finite for every $X$. Determining its
asymptotic growth requires more precise control of the interaction
between the prime-power factors of the cusp-order matrix. A first
step would be to determine the order of growth of the largest
reduced level as a function of $X$.

For odd $B>1$, Proposition~\ref{prop:leading} shows that the
leading coefficient of the genus polynomial is independent of $K$
and $D$ whenever the family is nonempty. The dependence of the
lower coefficients on these parameters remains to be determined.
A related problem is to characterize the triples $(B,K,D)$ for
which cancellation holds for every plane $U(t)$ with $t\mid B$.
In the case of Problem 13.7, the proof of Theorem~\ref{th:split}
uses the isolated dyadic sign to recover the isometry class of
the complement.

\clearpage
\section*{Disclosure of AI use}
While studying Richard Borcherds' paper \emph{Reflection groups of
Lorentzian lattices} \cite{Bor00}, it occurred to me to
ask an AI system to try some of the problems in its final section.
The results presented here grew out of that experiment, largely by
chance. I used OpenAI's ChatGPT (Codex) extensively to explore the
questions, formulate statements, develop proofs, write and run the
computations, search the literature, and draft the manuscript.
I do not seek any personal credit for these results.

\end{document}